\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\prf}[1]{\hyperref[#1]{\textnormal{Proof}}}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\newcommand{\vp}{v_p}

\newcommand{\Del}{\mathcal D}
\title[A fourth-order dilation at base eight]{A fourth-order dilation congruence for a factorial sum at base eight}
\hypersetup{pdftitle={A fourth-order dilation congruence for a factorial sum at base eight},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We study the change in a weighted factorial sum when its length is multiplied by an odd prime. We prove the fourth-order congruence of Z.-W. Sun for every positive multiplier, including multiples of the prime. A terminating identity of Feng and Hou gives decay along three sequences of lengths. Inverting a matrix of truncated moments then forces both a polynomial remainder and the constant term of an analytic quotient to vanish. The coefficient that survives is determined by a prime-length evaluation. We treat three and five by separate exact calculations. For the unweighted sum we record a proof using Beukers' modular theorem at split primes and a coefficient identity at inert primes.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
The binomial product in Conjecture~26 of Z.-W. Sun \cite{sun} has a short recurrence. The recurrence makes a sum over one block of length $p$ accessible, but the expected normalization involves the factorial ratio at the endpoint. This factor may itself have large valuation. We therefore keep the endpoint in the identities before taking congruences.

Let $p$ be an odd prime, $n\ge1$, and put
\[
 g_3(k)=\frac{(2k)!(3k)!}{(k!)^5}=\binom{2k}k^2\binom{3k}k,\qquad
 b=8,\qquad u_k=g_3(k)b^{-k},\qquad f(X)=10X+3.
\]
Write
\[
 S(n)=\sum_{k=0}^{n-1}f(k)u_k,\qquad D(n)=S(pn)-pS(n),\qquad
 H_a=\sum_{i=1}^a\frac1i .
\]
We normalize $v_p(p)=1$. A congruence modulo $p$ in $\mathbb Q_p$
means that the difference has valuation at least one. This convention
matters at three, where the right hand side below is $-49/24$.

\begin{introtheorem}[Sun's Conjecture 26(ii)]\label{fullbase}
For every odd prime $p$ and every $n\ge1$,
\[
 \frac{D(n)}{(pn)^4u_n}\equiv -\frac{49H_{p-1}}{4p^2}\pmod p .
\]
\hfill\prf{full26}
\end{introtheorem}
This is formula (2.27) of \cite{sun}. For $p\ge5$ the right hand side is integral, so in particular $D(n)\in(pn)^4u_n\Zp$. A congruence at $n=1$ does not by itself control this denominator when $p\mid n$.

\paragraph{The unweighted sum.}
For part (i) of the same conjecture the earlier evaluation in
\cite[Theorem~14.3]{periods} gives
\[
 \sum_{k=0}^{p-1}u_k\equiv
 \begin{cases}
 4x^2-2p& p=x^2+2y^2,\\
 0 & \left(\frac{-2}{p}\right)=-1
 \end{cases}\pmod {p^2}.
\]
Indeed, the factorial product has hypergeometric parameters
$1/2,1/3,2/3$ over $1,1$ and argument $108/8=27/2$.
The first component of the cited theorem applies away from its exceptional
primes. Direct summation for $p=3,5,7,13,47$ gives $7,0,0,0,0$
respectively modulo $p^2$. We include this consequence to identify
the precise contribution of the weighted result. Section~\ref{b8:unweighted}
also gives a direct argument based on Beukers \cite{b8beukers}
in the split case and polynomial identities in the inert case.

\section{Proof strategy and dependencies}
We start with the Wilf--Zeilberger pair of Feng and Hou \cite{FHpair}.
An estimate on lengths $mp^r$ with $m=1,2,3$ supplies more precision than is lost by inverting a moment matrix. The limit forces exact cancellation at the origin. This is the step that permits division by one more power of the multiplier. For $p\ge7$ the prime-length evaluation of Feng and Hou \cite{FHprime} identifies the remaining coefficient. We also derive this evaluation in Section~\ref{directprime}. At three and five we give bounded rational calculations instead.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,box/.style={align=center,draw=black!58,
  rounded corners=1.25pt,text width=58mm,inner sep=4pt,minimum height=10mm},
  input/.style={box,dashed,draw=citeblue},result/.style={box,draw=black!62,fill=black!6}]
\node[input] (n00) at (-3.48,-0.0){Feng and Hou \cite{FHpair}\\Terminating identity};
\node[box] (n01) at (3.48,-0.0){Digit blocks and Newton bounds\\Lemmas \ref{blocks} and \ref{newton}};
\node[box] (n10) at (-3.48,-1.56){Decay on $mp^r$\\Proposition \ref{towers26}};
\draw[->] (n00) -- (n10);
\node[box] (n11) at (3.48,-1.56){Division by a difference operator\\Lemma \ref{digitmatrix26}};
\draw[->] (n01) -- (n11);
\node[result] (n20) at (-3.48,-3.12){Exact cancellation\\Proposition \ref{vanish26}};
\draw[->] (n10) -- (n20);
\node[input] (n21) at (3.48,-3.12){Prime-length input \cite{FHprime} for $p\ge7$\\Small primes treated directly};

\draw[->] (n11.south west) -- (n20.north east);
\node[result] (end) at (0,-4.7) {Fourth-order congruence\\Theorem \ref{fullbase}};
\draw[->] (n20.south) -- (end.north west);
\draw[->] (n21.south) -- (end.north east);
\end{tikzpicture}
\end{center}
\section{Digit blocks and Newton truncation}
Write $\mathcal A=\Zp\langle X\rangle$ for the ring of power series whose coefficients are integral at $p$ and tend to zero. The factorial quotient gives
\[
 \frac{u_{k+1}}{u_k}=\frac{P(k)}{b(k+1)^3},\qquad
 P(X)=6(2X+1)(3X+1)(3X+2).
\]
For nonnegative $a$ set $R(a)=u_{pa}/u_a$ and
\[
 G(X)=\sum_{j=0}^{p-1}f(pX+j)
 \prod_{i=1}^j\frac{P(pX+i-1)}{b(pX+i)^3},\qquad
 h(a)=R(a)G(a)-pf(a).
\]
In particular $D(n)=\sum_{a<n}u_a h(a)$, where summation starts at zero.

\begin{lemma}\label{blocks}
We have $R(a)\in\Zp^\times$ and
$R(a+1)=V(a)R(a)$ for a restricted series $V(X)$ over $\Zp$.
The coefficients of $X^i$ in $V-1$ are divisible by $p$ for $i=0$, by $p^2$ for $i=1$ and by $p^i$ for $i\ge2$. Those of $G$ are divisible by $p^i$ for all $i$.
\end{lemma}
\begin{proof}
Write $g_3(a)=\prod_{q\in L}(qa)!/(a!)^{\sum_{q\in L}q}$, with $L=(2,3)$. Removing multiples of $p$ in the factorials at $pa$ leaves $g_3(a)$ times a unit. The ratio at successive $a$ is given by
\[
 U(X)=\prod_{j=1}^{p-1}(1+pX/j),\qquad
 V(X)=b^{1-p}
 \frac{\prod_{q\in L}\prod_{t=0}^{q-1} U(qX+t)}
      {U(X)^{\sum_{q\in L}q}} .
\]
Here $(p-1)!$ cancels by balance. The linear coefficient of $U$ is in $p^2\Zp$ by pairing $j$ with $p-j$. Translation by an integer preserves the stated bounds since terms of degree at least two are already divisible by $p^2$. Products and inversion of units preserve them as well. Fermat's theorem treats the constant factor. In $G$ each denominator is a unit at $X=0$, and the variable occurs only as $pX$. This proves the last claim.
\end{proof}

\begin{lemma}\label{newton}
With $\Delta f(a)=f(a+1)-f(a)$ one has
$\vp(\Delta^j h(0))\ge\lceil2j/3\rceil$.
For $K\ge1$ take $J=6K$ when $p=3$ and $J=3K$ otherwise. The polynomial
\[
 H(X)=\sum_{j=0}^{J-1}\frac{\Delta^j h(0)}{j!}
                 \prod_{i=0}^{j-1}(X-i)
\]
has integral coefficients at $p$ and $h(a)\equiv H(a)\pmod{p^K}$ for every integer $a\ge0$.
\end{lemma}
\begin{proof}
Give $c_iX^i$ weight $3\vp(c_i)-2i$ and a series the least weight of its terms. We work with series whose term weights tend to infinity, taking the weight of zero as infinity. Products have weight at least the sum. Translation by one does not lower weight and subtraction of the untranslated series raises it by at least two, by the binomial formula. Lemma~\ref{blocks} gives weight at least two to $V-1$ and at least zero to $G$. Thus
\[
 L(F)=V(X)F(X+1)-F(X)
      =\Delta F+(V(X)-1)F(X+1)
\]
raises weight by at least two. Since $\Delta(RF)(a)=R(a)L(F)(a)$, iteration and evaluation at zero give the asserted bound for the first term of $h$. The second has degree one with coefficients divisible by $p$, giving the same estimate. Now $\vp(j!)\le j/(p-1)$, so the coefficient of the falling factorial has valuation at least $j/6$ for $p=3$ and $5j/12$ otherwise. In the finite Newton formula for $h(a)$ every term $j\ge J$ vanishes modulo $p^K$.
\end{proof}

\section{The vanishing at the origin for base eight}\label{wz26}
In this section and the next two sections we let $p$ range over all odd primes. Our inputs are
the WZ pair of Feng and Hou \cite[p.~7]{FHpair} and their subsequent
prime-length congruence \cite{FHprime}. We establish the needed
dilogarithm identity directly in a completed ring of rational functions.
The fixed-precision congruence for
$S(p^r)/p^r$ in \cite{FHprime} alone would not imply the required
vanishing as $r$ tends to infinity.

\subsection{A finite identity}
Write $c=1/2$ and
\[
 P_n(k)=\prod_{i=1}^k\left(1-\frac{4n^2}{(i+n)^2}\right),
 \qquad A_n(k)=\frac{3n}{k+3n}P_n(k) .
\]
The zero $P_n(n)=0$ will control the upper endpoint.
\begin{lemma}\label{wzfinite26}
For every $n\ge1$,
\[
 S(n)=2n u_n\sum_{k=0}^{n-1}c^k A_n(k).
\]
\end{lemma}
\begin{proof}
In the pair of \cite{FHpair} put
\[
 J(j,k)=\frac{(-1)^k(3j+k-1)!(2j)!}
 {2^{3j+k}(j-k)!(j+k)!^2j!^2},\qquad
 \begin{aligned}
 U(j,k)&=j(j-k)J(j,k),\\
 V(j,k)&=-\tfrac12(10j^2+6jk+3j+k)J(j,k)
 \end{aligned}
\]
for $j\ge1$ and $0\le k\le j$. Both terms are zero for $k>j$.
Set $U(0,0)=0$ and $V(0,0)=-1/2$.
The identity $\Delta_j U=\Delta_k V$ follows by cancelling $J(j,k)$
and using
\[
 \frac{U(j+1,k)}{J(j,k)}
 =\frac{(3j+k)(3j+k+1)(3j+k+2)(2j+1)}
 {4(j+k+1)^2},\qquad
 \frac{J(j,k+1)}{J(j,k)}=-\frac{(3j+k)(j-k)}{2(j+k+1)^2}
\]
with the latter ratio interpreted as zero at $k=j$.
At $j=0$ the only nonzero difference on either side is $1/2$.
Summing over $0\le j,k<n$ gives $S(n)=6\sum_{k<n}U(n,k)$
since $V(j,0)=-f(j)u_j/6$. Finally $U(n,0)=n u_n/3$ and
the ratio in $k$ gives $U(n,k)=U(n,0)c^k A_n(k)$.
\end{proof}

\subsection{An analytic difference equation}
Let $E$ be translation by one on $\mathcal A=\Zp\langle X\rangle$,
$q=c^{p-1}$, and $\lambda=\log q$. Define
\[
 M(X)=\frac{q^X-1}{X}
       +q^X\sum_{b=1}^{p-1}\frac{c^b p}{pX+b}.
\]
The quotient at zero has its series value. All series here are
restricted, since $q\in1+p\Zp$ and $p$ is odd.

\begin{lemma}\label{doublezero26}
There is $L\in X^2\mathcal A$ with $(1-cE)L=M$.
\end{lemma}
\begin{proof}
On polynomials $(1-cE)$ is triangular with unit diagonal $1-c$.
Its inverse preserves integral coefficients and extends by
continuity to the restricted series. Put
$\mathcal S(F)=((1-cE)^{-1}F)(0)$ and $L=(1-cE)^{-1}M$.
Differentiation is continuous and commutes with this inverse.

We evaluate the two constants directly by rational functions and
integration within residue discs. The unit-index summation is
motivated by \cite[\S4]{dilations26}.

For $s=1,2$ put
\[
 D_s(y)=\sum_{b=1}^{p-1}\frac{y^b}{b^s}
 \sum_{j\ge0}\binom{-s}{j}\left(\frac p b\right)^j
 \left[(Y\,d/dY)^j(1-Y)^{-1}\right]_{Y=y^p}.
\]
These series belong to the $p$-adic completion of
$\Zp[y,(1-y)^{-1}]$ because $1-y^p$ reduces to $(1-y)^p$
and the $j$th summand contains $p^j$. At $y=0$ their expansions
are $\sum_{k\ge1,\ p\nmid k}y^k/k^s$, by the binomial series.
Hence
\[
 dD_2(y)=D_1(y)\,dy/y,\qquad
 D_1(y)=\frac1p\log\frac{1-y^p}{(1-y)^p},\qquad
 D_2(y^2)=2(D_2(y)+D_2(-y)).
\]
The last identity is taken after adjoining $(1+y)^{-1}$ before
completion. Identities of Taylor series at a regular point imply
identities in these rings. Indeed, after reduction modulo $p$, a
rational function regular at the point is determined by its Taylor
expansion. Division by $p$ and iteration prove injectivity on the
completion. This also applies after adjoining $y^{-1}$ and expanding
at $c$, where $c$ and $1-c$ are units. Consequently an element of
such a completed ring with zero differential is constant, by
characteristic zero in the Taylor series.

The subtraction $D_1(y)-D_1(1/y)$ vanishes by the logarithm formula,
so $D_2(y)+D_2(1/y)$ is a constant $I$ in the completion with
$y^{-1}$ adjoined. Evaluation at $-1$ gives $I=2D_2(-1)$ and
duplication at a square root of $-1$ gives $D_2(-1)=2I$.
These substitutions are valid over an unramified extension for
every odd $p$. Thus $I=D_2(-1)=0$.

In the same completed ring put $w=1-y^p$, $z=(1-y)^p$ and
\[
 J(y)=-\int_w^z \log\left(\frac{1-u}{y^p}\right)\frac{du}{u}.
\]
This is a power series calculation with $u=w+v$. Its logarithm
is $\log(1-v/y^p)$, its denominator is a unit at $v=0$,
and the upper bound $z-w$ belongs to $p$ times the ring. The
integrated series converges because its term in $(z-w)^{n+1}$
loses at most $\lfloor\log_p n\rfloor+v_p(n+1)$ digits for
$n\ge1$. Differentiation preserves the integral coefficient ring
and is continuous. Differentiating the convergent series, or
applying the endpoint rule since the integrand vanishes at $w$,
gives
\[
 dJ=-\log\left(\frac{1-z}{y^p}\right)\frac{dz}{z}
      +p\log(z/w)\frac{dy}{y}.
\]
Using $dz/z=p\,d(1-y)/(1-y)$ and the formulas for $D_s$, it
follows that $p^2(D_2(y)+D_2(1-y))+J(y)$ is constant.

Write $l=\log c$ with the usual logarithm of units, and put
\[
 B=-\int_c^{c^p}\log(1-u)\frac{du}{u}.
\]
All integrations here take place within a single residue disc.
At $y=-1$ substitute $u=1/t$ in $J$, using $2=1/c$. This gives
$J(-1)=-B-(p^2-1)l^2/2$.
At $y=c$ the endpoints of $J$ are $1-c^p,c^p$.
The substitution $u=1-t$ and integration of
$d(\log t\log(1-t))$ give
\[
 -\int_c^{1-c^p}\log(1-u)\frac{du}{u}
   =l^2-p l\log(1-c^p)-B .
\]
Consequently $J(c)=2B+(p^2-1)l^2$.
Comparing the constant at $-1$ and $c$, using $D_2(2)=-D_2(c)$,
gives
\[
 p^2D_2(c)=-B-\tfrac12(p^2-1)l^2.
\]
Division by three here is in $\mathbb Q_p$, also when $p=3$.

We return to $\mathcal S$. For $s=1,2$,
\[
 \mathcal S\left(q^X\sum_{b=1}^{p-1}\frac{c^b}{(pX+b)^s}\right)
 =D_s(c).
 \tag{*}\label{unitindex26}
\]
Indeed $\mathcal S(q^XX^j)$ is
$(Y\,d/dY)^j(1-Y)^{-1}$ at $Y=cq=c^p$, by applying the inverse
to $q^X$ then differentiating in $q$. Expand $(pX+b)^{-s}$
in $pX/b$ to get the claim.

For the first term of $M$ use
$(q^X-1)/X=\int_0^\lambda e^{tX}\,dt$ and
$\mathcal S(e^{tX})=(1-ce^t)^{-1}$. The expansions converge in
coefficient norm, also after integration, by
$\vp(\lambda)\ge1$ and $\vp((j+1)!)\le j/(p-1)$.
Using $(1-ce^t)^{-1}=1-(d/dt)\log(1-ce^t)$ gives
\[
 \begin{aligned}
 L(0)&=\int_0^\lambda\frac{dt}{1-ce^t}+pD_1(c)
       =\lambda-(p-1)l=0,\\
 L'(0)-\lambda L(0)
     &=\int_0^\lambda\frac{(t-\lambda)\,dt}{1-ce^t}-p^2D_2(c)\\
     &=-\tfrac12\lambda^2-\lambda l-B-p^2D_2(c)=0 .
 \end{aligned}
\]
The last calculation integrates by parts and substitutes $u=ce^t$.
Both cancellations use $1-c=c$ and $\lambda=(p-1)l$.
\end{proof}

\subsection{Estimates on three sequences of multipliers}
In the next proof $O_p(p^h)$ denotes a quantity of valuation
at least $h-C$ for a fixed constant $C$ independent of the height
and summation index.

\begin{proposition}\label{towers26}
For $m\in\{1,2,3\}$ and $n=mp^r$, $r\ge1$,
\[
 D(n)=O_p(p^{4r}).
\]
\end{proposition}
\begin{proof}
For a positive integer $a$, the sum of $i^{-2}$ over
$1\le i\le pa$, $p\nmid i$, belongs to $p^{\vp(a)}\Zp$.
For $s=\vp(a)$ partition into blocks of length $p^{s+1}$.
The sum over one block is zero modulo $p^s$ by induction, since
reducing modulo $p^s$ gives $p$ lifts of each unit. Pairing
$i$ with $pa-i$ shows the sum of $i^{-1}$ is in
$p^{2s+1}\Zp$ by expansion through the linear term in $pa$.
These estimates imply
\[
 \frac{g_3(pn)}{g_3(n)}=1+O_p(p^{3r}).
\]
Indeed, on removing multiples of $p$, the quotient of
$\binom{pAn}{pBn}$ by $\binom{An}{Bn}$ is the product of
$1+p(A-B)n/i$ over the unit indices up to $pBn$.
The first two elementary symmetric sums of the $1/i$ have orders
at least $2r+1$ and $r$, respectively, and the rest are integral.
Apply this to $(A,B)=(2,1),(3,1)$.

Group the sum of Lemma~\ref{wzfinite26} for $pn$ into indices
$pa+b$, $0\le b<p$. Write $t=a+3n$ and
\[
 Z_a=\prod_{\substack{1\le i\le pa\\p\nmid i}}
       \left(1-\frac{4p^2n^2}{(i+pn)^2}\right),
 \qquad
 V_a=1+\sum_{b=1}^{p-1}c^b
 \frac{pt}{pt+b}\prod_{i=1}^b
 \left(1-\frac{4p^2n^2}{(pa+i+pn)^2}\right).
\]
Separating the multiples of $p$ in $P_{pn}(pa)$ gives exactly
\[
 \frac{D(n)}{2pn u_n}=\sum_{a=0}^{n-1} c^a A_n(a)
  \left(q^t\frac{g_3(pn)}{g_3(n)} Z_a V_a-1\right).
\]
For $0\le a<n$ set $s_a=\min(\vp(a),r)$, with $\vp(0)=+\infty$.
Expanding the product for $Z_a$ through order two in $n$ and
using the reciprocal-square bound gives
$Z_a=1+O_p(p^{2r+s_a})$.
In $V_a$ each inner product can be replaced by one with the same
error in $V_a$, since $t\in p^{s_a}\Zp$. The expression in
parentheses is therefore
\[
 t M(t)+O_p(p^{2r+s_a}).
\]

For $1\le a<n$ we have $\vp(a)\le r$ and $\vp(a+3n)\le\vp(a)+2$.
Indeed, when $\vp(a)=r$ one has $a/p^r\in\{1,2\}$
and $a/p^r+3m\le11$, while below order $r$ the valuations agree.
For $1\le i\le n$ the order of $i+n$ exceeds $r$ only when
$i/p^r$ is an integer and $p\mid(i/p^r+m)$. There are at most
three such indices and the excess is at most one, since $2m\le6$.
Thus $P_n(a)=O_p(1)$ and $A_n(a)=O_p(p^{r-s_a})$, also at $a=0$.
All errors after multiplication by $A_n(a)$ are $O_p(p^{3r})$.
The main term is $3n$ times
\[
 \begin{aligned}
 \sum_{a=0}^{n-1} c^a P_n(a)M(a+3n)
 &= L(3n)+\sum_{a=1}^{n}c^a
  \big(P_n(a)-P_n(a-1)\big)L(a+3n)\\
 &= L(3n)-4n^2\sum_{a=1}^{n}c^a P_n(a-1)
                     \frac{L(a+3n)}{(a+n)^2}.
 \end{aligned}
\]
Here the endpoint uses $P_n(n)=0$. By Lemma~\ref{doublezero26},
the quotient in the sum is bounded uniformly, since
$\vp(a+3n)\ge\min(\vp(a),r)$ and $\vp(a+n)$ exceeds this minimum
by at most one. The whole display is $O_p(p^{2r})$.
Multiplication by $2pn u_n$ proves the proposition.
\end{proof}

\section{Detecting the remainder by a moment matrix}\label{moments26}
For the base-eight problem we can test exact divisibility by a
difference operator using only the three sequences just estimated.
This also works at three, where the cubic leading coefficient of
$P$ is not a unit.

Put $b_0=8$ if $p\ne5$ and $b_0=108$ if $p=5$.
Write $v_j=g_3(j)b_0^{-j}$, $e=3$ if $p\ne5$ and $e=2$ if $p=5$.
For $0\le i<e$ form the functions
\[
 T_i(a)=\frac{1}{v_a}\sum_{k=pa}^{pa+p-1}k^i v_k,\qquad
 h_0(a)=(b_0/8)^a h(a),
\]
where $h$ is the digit discrepancy of Section~3 at base eight.
Then $D(n)=\sum_{a<n} v_a h_0(a)$. In this section the difference
operator is
\[
 \Del_{b_0}Z(X)=P(X)Z(X+1)/b_0-X^3 Z(X).
\]
Since $v_{a+1}=v_a P(a)/(b_0(a+1)^3)$, the basic telescoping identity is
\[
 \sum_{a=0}^{n-1}v_a(\Del_{b_0}Z)(a)=n^3 v_n Z(n).
\]
The functions $T_i,h_0$ have restricted series whose degree-$j$
coefficients satisfy the following bounds.
Indeed the proof of Lemma~\ref{newton} applies unchanged to
each weight $X^i$. At five, multiplying by $(108/8)^X$ preserves
the difference estimate since its base is one modulo five.
More explicitly, the operator $V(X)E-1$ in that proof is replaced
by $(108/8)V(X)E-1$, which still raises weight by at least two.
The term $p(108/8)^X f(X)$ has the same difference bound by
the degree of $f$. Passing from differences of index $k$ to
degree $j\le k$ uses the bound
$2k/3-\vp(k!)\ge 2k/3-(k-1)/(p-1)$ for $k\ge1$.
In particular the degree-$j$ lower bound we shall use is
\[
 \min_{k\ge j}\{\lceil 2k/3\rceil-\vp(k!)\}
 \ \ge\ j\big(2/3-1/(p-1)\big).
\]

\begin{lemma}\label{digitmatrix26}
There are a matrix $B\in M_e(\Zp)$, a vector $d\in\Zp^e$
and series $Z_i\in p^3\mathcal A$ for $p\ge5$,
$Z_i\in 3^2\mathcal A$ for $p=3$, and $Z\in\mathcal A$ such that
\[
 T_i=\sum_{j=0}^{e-1}B_{ji}X^j+\Del_{b_0}Z_i,\qquad
 h_0=\sum_{j=0}^{e-1}d_jX^j+\Del_{b_0}Z.
\]
Moreover $p^2B^{-1}$ is integral.
\end{lemma}
\begin{proof}
For $p\ne5$ the coefficient $108/8-1=25/2$ is a unit.
Descending polynomial division is therefore a contraction and
extends to restricted series. We treat the regular primes first.

\smallskip\noindent
\emph{The determinant at $p\ge7$.}
Set $z=108/8$ and $H(Y)=(Y+1/2)(Y+1/3)(Y+2/3)$.
Write $R_0(X)=v_{pX}/v_X$ by interpolation. We have
\[
 T_i(X)=R_0(X)\sum_{k=0}^{p-1}(k+pX)^i z^k
          \prod_{a=1}^k\frac{H(pX+a-1)}{(pX+a)^3}.
\]
Here $R_0(X)\equiv(8^{1-p})^X\bmod p^3\mathcal A$.
In fact $U(X)$ of Lemma~\ref{blocks} is one modulo $p^3$
by the reciprocal-square sum modulo $p$ and pairing.
Thus the congruence holds on nonnegative integers.
Both series have degree at most three modulo $p^3$ by
the difference estimate and the exponential series, so evaluation
at $0,1,2,3$ gives it coefficientwise.
In particular each $T_i$ has degree at most two modulo $p^3$,
hence $Z_i\in p^3\mathcal A$.
The $j$th row of $B$ is divisible by $p^j$, for $0\le j\le2$.

In $\Fp[Y]/(Y^3)$ use an indeterminate $x$ and put
\[
 F(x,Y)=\sum_{k=0}^{p-1}x^k\prod_{a=1}^k
            \frac{H(Y+a-1)}{(Y+a)^3},\quad
 \theta=x\frac{d}{dx},\quad
 W(x)=\det\big([Y^j](\theta+Y)^iF\big)_{0\le i,j\le2}.
\]
Then $\det B/p^3\equiv W(z)\bmod p$.
Indeed after division of the rows by $p^j$ the factor $R_0$
acts modulo $p$ by multiplication by a series of constant term one
in $\Fp[Y]/(Y^3)$, which has determinant one.

The truncated equation is exact in this ring:
\[
 (\theta+Y)^3F=xH(\theta+Y)F .
\]
The constant term vanishes by $Y^3=0$ and the omitted term
at $x^p$ contains three factors $Y$ from the three roots of $H$.
In the first-order system for the rows the last diagonal entry
is $3x/(2(1-x))$. The additional right action of $-Y$ has
trace zero. Differentiating the determinant gives
$(1-x)W'=\tfrac32 W$.

For the degree and the leading coefficient let
$m_0=\lfloor p/3\rfloor$, $m_1=(p-1)/2$,
$m_2=\lfloor2p/3\rfloor$. The three roots of $H(X)$ modulo $p$
are the $m_i$. Column $j$ has degree at most $m_j$, and its
coefficient there is the vector $(1,m_j,m_j^2)^{\mathsf t}$
times
\[
 C_j=\frac{1}{m_j!^3}
       \prod_{t=0}^2\ \prod_{\substack{0\le a<m_j\\a\ne m_t}}(a-m_t).
\]
For $j\le t$ the inner product is
$(-1)^{m_j}m_t!/(m_t-m_j)!$. For $j>t$ it is
$(-1)^{m_t}m_t!(m_j-m_t-1)!$. Thus
$\prod C_j=(-1)^{m_0+m_1+m_2}/\prod_{t<j}(m_j-m_t)$.
The Vandermonde determinant cancels the denominator, so the
degree is $l=3(p-1)/2$ with leading coefficient $(-1)^l$.
The differential equation, expanded at $x=1$, permits only
degrees $(p-3)/2$ and $l$ in $1-x$. Since $W(0)=1$, it follows
that $W=(1-x)^l$. This proves $\vp(\det B)=3$.
The row divisibilities give $p^2B^{-1}$ integral.

\smallskip\noindent
\emph{The prime three.}
Here $R_0\equiv1\bmod 9\mathcal A$. Indeed its residues modulo
$27$ at $0,1,2,3$ are $1,10,19,1$, so the first three Newton
coefficients after the constant are divisible by nine.
For $j\ge4$ one has $\lceil2j/3\rceil-v_3(j!)\ge2$.
In the expression for $T_i$ the terms with $k=1,2$ before
multiplication by $R_0$ have degree-$j$ coefficients divisible
by $3^{j+1}$, since $P(3X+a-1)$ is divisible by three and
the denominators are units. The term for $k=0$ is $(3X)^i$.
Consequently the terms of degree at least three are in $9\mathcal A$
in column zero and $27\mathcal A$ in columns one and two.
After division we have
\[
 B\in\begin{pmatrix}
 1+3\Zp&3\Zp&3\Zp\\
 9\Zp&3+9\Zp&9\Zp\\
 9\Zp&27\Zp&9+27\Zp
 \end{pmatrix}.
\]
The determinant has valuation three and all cofactors are
divisible by three. This proves the required assertions.

\smallskip\noindent
\emph{The prime five.}
At $b_0=108$ the leading coefficient of
$\Del_{b_0}X^{j-2}$ is $(2j-1)/2$. In descending elimination all other coefficients of each divisor are integral at five.
Along any chain of substitutions a given degree $k$ occurs at most once.
Thus the product of possible denominators divides $\prod_{k=2}^j(2k-1)$ up to a unit.
By the factorial valuation formula, division of a monomial of degree $j\ge2$ loses at most
$L_j=v_5((2j)!)-v_5(j!)\le j/4+\log_5(2j)$ digits in division.
The coefficient bound $5j/12$ thus proves convergence of the
division on our inputs, without using the geometric comparison.
For $j>60$ the difference $j/6-\log_5(2j)$ exceeds five.
Interpolation at $0,\ldots,60$ therefore gives the exact
quotient and remainder modulo $5^5$: reducing $X^j$ by the monic
interpolation polynomial for $j>60$ costs no denominators and
the subsequent division loses at most $L_j$.
The calculation in \texttt{moments26.py} gives
\[
 B^{\mathsf t}\equiv\begin{pmatrix}50&100\\9&75\end{pmatrix}
 \pmod{125},\qquad Z_0,Z_1\equiv0\pmod{125\mathcal A},
 \]
 \[
 d\equiv0,\qquad Z\equiv1250X\pmod{5^5}.
\]
In particular $v_5(\det B)=2$. To reproduce these small rational
calculations, for each input $y$ form
$\sum_{j=0}^{60}\Delta^jy(0)\binom Xj$.
Subtract $\Del_{108}X^{j-2}$ times the current degree-$j$
coefficient divided by $(2j-1)/2$ for $j=60,\ldots,2$.
The remaining constant and linear coefficients form the indicated
column, or $d$ for the last input. All intermediate divisions can
be done in $\mathbb Q$.
\end{proof}

\begin{proposition}\label{vanish26}
One has $d=0$ and $Z(0)=0$ exactly. In particular
\[
 D(n)=n^3u_n\,\mathcal F(n),\qquad
 \mathcal F(X)=(8/b_0)^X Z(X)\in X\mathcal A
\]
for every $n\ge1$.
\end{proposition}
\begin{proof}
Take the square matrices
\[
 C_r=\left(\sum_{a<mp^r}v_a a^j\right)_
                   {1\le m\le e,\ 0\le j<e},
\]
where $0^0=1$. Grouping into blocks and using
Lemma~\ref{digitmatrix26} gives
\[
 C_{r+1}=C_r B+E_r,\qquad
 (E_r)_{mi}=(mp^r)^3 v_{mp^r} Z_i(mp^r).
\]
All entries of $E_r$ are divisible by $p^{3r+3}$. At three
one uses $v_3(g_3(mp^r))=v_3(g_3(m))\ge1$ for $1\le m\le3$.

For $p\ge5$ the matrix $C_0$ is invertible over $\Zp$, by
subtracting consecutive rows and using the Vandermonde matrix
at $0,\ldots,e-1$. The weights $v_0,\ldots,v_{e-1}$ are units.
At three the determinant of $C_3$ has valuation $13$ and the
minimum valuation of its cofactors is $4$, by direct evaluation
of the nine sums of length at most $81$ in \texttt{moments26.py}.
Thus, with $\delta=0$ for $p\ge5$ and $\delta=3$ at three,
\[
 p^{2r+\delta} C_r^{-1}\ \text{is integral for all } r\ge\delta .
\]
Indeed $C_r^{-1} E_r B^{-1}$ has entries of order at least
$r+1-\delta$ under the induction hypothesis. Factoring
$C_{r+1}=C_r(I+C_r^{-1}E_r B^{-1})B$ proves the step.

Summing the last equation of Lemma~\ref{digitmatrix26}
against $v_a$ at $n=mp^r$ gives
\[
 (C_r d)_m=D(n)-n^3v_n Z(n)=O_p(p^{3r})
\]
by Proposition~\ref{towers26}. Applying the inverse bound and
letting $r\to\infty$ gives $d=0$. For $n=p^r$ we have
$\vp(v_n)=\vp(g_3(1))$, independent of $r$. The same identity
now gives $Z(p^r)=O_p(p^r)$, so continuity yields $Z(0)=0$.
Finally telescoping at arbitrary $n$ gives the asserted formula.
\end{proof}

\subsection{A direct verification of the prime input}\label{directprime}
We include a finite derivation of the height-one evaluation of
Feng and Hou \cite{FHprime}. Let $p\ge7$, $q=(2^{p-1}-1)/p$,
$\beta=B_{p-3}$ with $B_j$ the Bernoulli numbers ($B_1=-1/2$), $H=H_{p-1}$, and write
\[
 L_{s_1\cdots s_d}(x)=
 \sum_{1\le k_1<\cdots<k_d<p}\frac{x^{k_d}}{k_1^{s_1}\cdots k_d^{s_d}} .
\]
At $x=c=1/2$ abbreviate $L_1,L_2,L_3,L_{11},L_{12},L_{21},L_{111}$
by $A,B,C,D,E,F,G$ in that order. We use
$H\equiv-p^2\beta/3\bmod p^3$ and
$\sum_{k=1}^{(p-1)/2}k^{-3}\equiv-2\beta\bmod p$,
as proved by doubling below.

First, modulo $p$, one has
\[
 E=F+\beta,\qquad G=C,\qquad C+F=-3\beta/8 .
\]
Indeed $L_1(x)=L_1(1-x)$ follows by expanding
$(1-x^p-(1-x)^p)/p$. The rules for differentiation at the
last index give $L_{11}(x)=-L_2(1-x)$,
$L_{111}(x)=L_3(1-x)$ and $L_{12}(x)=L_{21}(1-x)+\beta$.
For the derivative of a final one use
$(1-x)L_{s1}'(x)=L_s(x)-x^{p-1}L_s(1)$.
The needed constants are
$L_2(1)=L_3(1)=L_{11}(1)=0$ and $L_{21}(1)=-\beta$.
For the latter insert
$\sum_{i<k}i^{p-3}=(B_{p-2}(k)-B_{p-2})/(p-2)$
and sum after division by $k$. Only the coefficient of $k$
in the numerator contributes. All polynomial degrees are less
than $p$, so the derivatives and constants determine the identities.
Next $L_{111}(2)=L_3(-1)=-\beta/2$ by summing even indices.
Reversing all three indices by $k\mapsto p-k$ in $L_{111}(2)$
gives $-2(G+F+E+C)$: for the new minimum $k$, the sum over
$k<i<j<p$ of $1/(ij)$ equals
$\sum_{i<j\le k}1/(ij)+\sum_{i\le k}1/i^2$.
This proves the third relation.

The binomial theorem and its integral give
\[
 A-pD+p^2G\equiv q/(1+pq)\pmod{p^3},\qquad
 B+D-p(E+G)\equiv H/p\pmod{p^2}.
\]
For the first congruence expand
$(1-(1-c)^p-c^p)/p$ by
$(-1)^{k-1}\binom{p-1}{k-1}=\prod_{i<k}(1-p/i)$.
For the second expand
$\sum_{k=1}^{p-1}(-c)^k\binom{p-1}k/k
=\sum_{k=1}^{p-1}((1-c)^k-1)/k$ through order two in $p$.
The identity follows by differentiation in $c$ and evaluation at zero.
Convolution gives
\[
 A^2\equiv2D+2c^p\{H/p-B-D+p(E+C)\}\pmod{p^2},\qquad
 2AB\equiv2E+F-3C\pmod p .
\]
For $A^2$ the coefficient at $x^n$ before specializing is
$2H_{n-1}/n$ for $n<p$, $2H/p$ for $n=p$, and
$2(H-H_j)/(p+j)$ for $n=p+j>p$.
For $AB$ use
$1/(ik^2)=1/(nk^2)+(1/i+1/k)/n^2$ when $i+k=n$.
The part below $p$ is $F+2E$, that at $p$ vanishes modulo $p$,
and the part above gives $-c^p(F+2E+3C)$ by summing over
$j<k<p$ for $n=p+j$ (the term $j=p-1$ is empty).
These computations give
\[
 A\equiv q,\quad D\equiv -B\equiv q^2/2,\quad
 C\equiv q^3/6+7\beta/48,\quad F\equiv-q^3/6-25\beta/48\pmod p .
\]
More precisely the braces in the formula for $A^2$ are
$p(C-G)\equiv0\bmod p^2$. Thus $A\equiv q-pq^2/2\bmod p^2$,
$D\equiv(q^2-pq^3)/2\bmod p^2$, and substitution gives
\[
 \begin{aligned}
 A&\equiv q-pq^2/2+p^2(q^3/3-7\beta/48)\pmod{p^3},\\
 B&\equiv-q^2/2+p(q^3/2+7\beta/24)\pmod{p^2}.
 \end{aligned}
\]
Finally expand Lemma~\ref{wzfinite26} at $n=p$ to obtain
\[
 \sum_{k<p}c^k A_p(k)
 \equiv1+3pA-9p^2 B+p^3(15C-12F)
 \equiv(1+pq)^3+\tfrac{43}8p^3\beta\pmod{p^4}.
\]
Indeed the $k$th factor after extracting $3p/k$ for $k>0$ is
$(1-p/k)(1+p/k)^{-2}P_p(k-1)$.
Also $\prod_{i=1}^{p-1}(1+tp/i)\equiv1+t(t+1)pH\bmod p^4$
for $t=1,2$ by pairing the inverse sums.
Thus $g_3(p)/g_3(1)\equiv1+10pH\bmod p^4$.
Using $8^{1-p}=(1+pq)^{-3}$ gives
$S(p)\equiv3p+(49/8)p^4\beta\bmod p^5$.

\section{Proof of the full base-eight congruence}\label{full26}
\begin{proposition}\label{sun26solution}
For every odd prime $p$ and every positive integer $n$,
\[
 \frac{S(pn)-pS(n)}{(pn)^4 u_n}
       \equiv-\frac{49H_{p-1}}{4p^2}\pmod p.
\]
\end{proposition}
\begin{proof}
Put $T=-49p^2 H_{p-1}/4$. By Proposition~\ref{vanish26}
it suffices to show $\mathcal F\equiv TX\bmod p^5\mathcal A$.
The zero constant in that proposition is essential, as we will
divide this series by $X$.

At five, Lemma~\ref{digitmatrix26} gives the result since
$T\equiv1250\bmod 5^5$ and $(8/108)^X\equiv1\bmod 5\mathcal A$.
At three use the same rational interpolation calculation with
$0,\ldots,36$ on $h_0$, dividing by $\Del_8$ in descending
degrees with leading coefficient $25/2$.
The tail bound $j/6$ for $j>36$ and contractive division
justify the calculation modulo $3^5$.
It gives $Z\equiv108X\equiv TX\bmod 3^5\mathcal A$.
These checks are included in \texttt{moments26.py}.

Now let $p\ge7$. We justify the degree bound directly.
Writing $R_0(X)=(8^{1-p})^X\Phi(X)$, one has
$\Phi\equiv1\bmod p^3\mathcal A$ and
$\deg(\Phi\bmod p^4)\le3$. For the latter assertion, the
difference bound for $\Phi$ gives degree at most four modulo
$p^4$ (check $j=5,6,7$ and use $j/2$ thereafter).
By Lemma~\ref{blocks}, the quotient $\Phi(a+1)/\Phi(a)$
on nonnegative integers is one plus $p^3$ times a polynomial
of degree at most two modulo $p^4$. Indeed $U$ has this form,
as $\sum_{i=1}^{p-1}i^{-3}\equiv0\bmod p$ and the first
two reciprocal sums vanish modulo $p$. Multiplying for
$0\le a<X$ gives degree at most three, since the sums of the
first two powers use only the denominators two and six.
Evaluation at $0,\ldots,4$ suffices for the coefficient conclusion.

In the notation of Section~3, $h_0=R_0G-pf$.
Since $[X^j]G\in p^j\Zp$ and $R_0$ has degree at most two
modulo $p^3$, division gives $Z\in p^3\mathcal A$.
At zero the equation $h_0=\Del_8 Z$ therefore gives $G(0)\in p\Zp$.
It follows that $(\Phi-1)G$ has degree at most four modulo $p^5$:
the part of $G$ that matters is linear modulo $p^2$.
Also $(8^{1-p})^X$ has degree at most four modulo $p^5$
by the exponential estimate, and its nonconstant coefficients
are in $p\Zp$. Thus $h_0$ has degree at most four modulo $p^5$.
Division and $Z(0)=0$ give $\mathcal F(X)\equiv\mathcal F(1)X$
modulo $p^5\mathcal A$.

The case of height one of Feng and Hou \cite{FHprime} gives
$S(p)-3p\equiv(49/8)p^4 B_{p-3}\bmod p^5$.
Since $u_1=3/2$, this means
$\mathcal F(1)\equiv(49/12)p^4 B_{p-3}\bmod p^5$.
For completeness let $J=\sum_{k=1}^{p-1}k^{-2}$.
Permuting nonzero residues by doubling yields
\[
 3J\equiv p\sum_{k>p/2}^{p-1}k^{-3}
 \equiv -p\sum_{k=1}^{(p-1)/2} k^{p-4}
 \equiv 2p B_{p-3}\pmod{p^2}.
\]
Here the first congruence uses
$4(2k-p)^{-2}\equiv k^{-2}+pk^{-3}$ and the last uses
the power sum formula and
$B_l(1/2)=(2^{1-l}-1)B_l$ for the Bernoulli polynomials.
Their coefficients through degree $p-3$ are $p$-integral
by the defining recurrence.
Pairing $k$ with $p-k$ and using the vanishing reciprocal-cube
sum modulo $p$ gives
$H_{p-1}\equiv-pJ/2\equiv-p^2B_{p-3}/3\bmod p^3$.
Hence $\mathcal F(1)\equiv T\bmod p^5$ as required.
\end{proof}
\section{The unweighted companion at base eight}\label{b8:unweighted}
We give a second route to the unweighted statement of Conjecture~26(i).
The split case is a specialization of Beukers' modular result.
\begin{proposition}\label{b8:companion}
For every odd prime $p$,
\[
 \sum_{k=0}^{p-1}u_k\equiv
 \begin{cases}
 4x^2-2p &\text{if }(-2/p)=1,\quad p=x^2+2y^2,\\
 0 &\text{if }(-2/p)=-1
 \end{cases}\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
At $p=3$ the sum is $175/16\equiv-2\bmod9$. In the split case
$p>3$ take $\alpha=(1+\sqrt{-2})/3$ in the upper half plane.
The ring $\mathbb Z[\sqrt{-2}]$ is Euclidean for the norm, since
rounding both coordinates gives squared error at most $3/4$.
Thus a root of $X^2+2$ modulo $p$ yields a principal ideal
of index $p$ and hence $p=x^2+2y^2$. In a fixed $p$-adic embedding
choose the sign of $y$ so that $\pi=x+y\sqrt{-2}$ is a unit.
Apply \cite[Theorem~1.15, Remark~1.14 and \S9.3]{b8beukers}.
The modular family there has coefficients $g_3(k)$, level $3$,
group $\Gamma_0(3)+\langle3\rangle$, and parameter $t(\alpha)=1/8$.
It satisfies Assumption~(II) of that theorem. The remaining conditions
hold since $3|\alpha|^2=1$, $3(\alpha+\bar\alpha)=2$, $p\nmid3$,
and with $c=3y,d=x-y$ one has $3\mid c$ and
$c\alpha+d=\pi$. The parameter is integral at $p$. It follows that
$\sum_{k<p}u_k\equiv\pi^2\bmod p^3$. Since $\pi+\bar\pi=2x$
and $\bar\pi=p/\pi$, reduction modulo $p^2$ gives the result.

For the inert case we give the coefficient argument in detail.
Let $w$ be a root of $w(1-w)=27/8$ in the integers of an
unramified extension of $\mathbb Q_p$, for instance
$w=(2-5\sqrt{-2})/4$. We have the polynomial congruence
\begin{equation}\label{b8:clausen}
 \sum_{k<p}g_3(k)\left(\frac{w(1-w)}{27}\right)^k
 \equiv\left(\sum_{k<p}\frac{(3k)!}{k!^3}\left(\frac w{27}\right)^k
        \right)^2\pmod{p^2}.
\end{equation}
Here is a verification. The infinite series $y$ inside the square
satisfies $r y''+r'y'-(2/9)y=0$, $r=w(1-w)$, by its coefficient
ratio. Locally at zero write $y=Y(z)$ with $z=4r$. Then
$z(1-z)Y''+(1-3z/2)Y'-Y/18=0$. If $Y''=aY'+bY$,
the square $Z=Y^2$ satisfies
\[
 Z'''=3aZ''+(a'+4b-2a^2)Z'+(2b'-4ab)Z .
\]
Substitution gives
$\theta^3 Z=z(\theta+1/2)(\theta+1/3)(\theta+2/3)Z$,
where $\theta=z\,d/dz$. Thus $Z=\sum_{k\ge0}g_3(k)(z/108)^k$
by the recurrence and $Z(0)=1$. This proves agreement below degree
$p$ in $w$. Above that threshold every retained term on the left
has $k\ge p/2$, hence valuation at least two. On the right the
two indices $i,j<p$ satisfy $i+j\ge p$, so
$\lfloor3i/p\rfloor+\lfloor3j/p\rfloor\ge2$.
This proves \eqref{b8:clausen}.

Set $m=(p-1)/2$ and $d=w/27$ for this paragraph. Over
$\overline{\mathbb F}_p$ the sum inside the square reduces to
\[
 [X^{p-1}]\big(4X^3+(X+d)^2\big)^m
 =\sum_{3k\le p-1}\binom mk4^k\binom{p-1-2k}k d^k.
\]
Indeed $4^k\binom mk=(-1)^k\binom{2k}k$ and
$\binom{p-1-2k}k=(-1)^k\binom{3k}k$ in the field.
The vanishing of this coefficient is invariant under affine changes
of $X$ and multiplication of the cubic by a nonzero scalar. Indeed, terms of degrees $p$ through $3m<2p-1$ contribute nothing upon
translation since $\binom l{p-1}\equiv0$ in that range.

The cubic $4X^3+(X+d)^2$ is equivalent by these operations to
$X^3+4X^2+2X$ over the algebraic closure. To verify this,
normalize to a monic cubic, remove the quadratic term and write
the result as $X^3+aX+b$. For both polynomials
$4a^3+27b^2\ne0$ and $1728\cdot4a^3/(4a^3+27b^2)=8000$.
For the first this invariant is $(1-24d)^3/(d^3(1-27d))$,
which simplifies by $w(1-w)=27/8$ and has nonzero denominator.
For the second one has $a=-10/3$, $b=56/27$.
Equality of the invariants allows a scaling by $u$ with
$u^2=a_1/a_2$ and $u^3=b_1/b_2$ whenever all coefficients
are nonzero, since $(a_1/a_2)^3=(b_1/b_2)^2$.
If either coefficient vanishes on one side, it also vanishes
on the other and one simply takes a square or cube root for
the remaining coefficient. This includes the small characteristics
five and seven.

Finally write $R_m(a,b)=[X^m](X^2+aX+b)^m$. Its generating
series is $(1-2at+(a^2-4b)t^2)^{-1/2}$, by expanding
$\sum_{j\ge0}\binom{2j}j b^j t^{2j}/(1-at)^{2j+1}$.
Through degree $m$ the exponent $-1/2$ may be replaced by $m$
in characteristic $p$. Consequently
\[
 R_m(4,2)=R_m(-8,8)=(-2)^m R_m(4,2)
 \quad\text{in }\mathbb F_p .
\]
The middle expression is $[t^m](1-8t+8t^2)^m$.
In the last equality one rescales the linear and quadratic coefficients by $-2$ and $(-2)^2$, respectively.
Inertness gives $(-2)^m=-1$. Thus the coefficient vanishes,
and \eqref{b8:clausen} proves the required divisibility.
\end{proof}

\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

Run \texttt{python3 moments26.py} with assertions enabled. It implements
the finite matrix and interpolation calculations of Lemma~\ref{digitmatrix26}
and Propositions~\ref{vanish26} and~\ref{sun26solution} over the rationals.
In particular, the orders at three of the determinant and of the smallest
cofactor are $13$ and $4$, and the two quotient polynomials at three
and five reduce to $108X$ and $1250X$ at the indicated precisions.
The finite identities used in the proof are distinguished from the
additional tests in \texttt{python3 verify26.py}. That program sums the
original formulas directly for the odd primes below $101$, including
all five exceptional primes for the unweighted evaluation. It checks
the weighted statement by clearing the entire denominator before
testing the valuation, also at multipliers divisible by $p$.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.

\end{document}